\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfauthor={Michael Gofman},
  pdftitle={The Sharp Constant for Spectrally Light Vertex Sets}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\R/\Z}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newtheorem*{theorem}{Theorem}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 1pt}
\begin{center}
{\LARGE\bfseries The Sharp Constant for Spectrally Light Vertex Sets\par}
\vspace{9pt}
{\large Michael Gofman\par}
\smallskip
The Hebrew University of Jerusalem\\
\href{mailto:gofman@mail.huji.ac.il}{\texttt{gofman@mail.huji.ac.il}}\\[5pt]
December 15, 2026
\end{center}

\begin{abstract}
Every finite undirected graph with nonnegative edge weights and Laplacian
$L$ has a vertex set $S$ of size at least $\eps n/2$ with $L_{G[S]}\preceq\eps L$
for $0<\eps<1$, where $n$ is the number of vertices. This answers Question~6 of First Proof with the sharp constant $1/2$.
The same periodic energy gives a $k$-coloring whose monochromatic edges have Laplacian
at most $(2/k)L$. Both results were verified in Lean~4.
\end{abstract}

For a graph $G$ on $n$ vertices, let $L$ be its Laplacian and $L_S$ that of $G[S]$,
extended by zero rows and columns outside $S$. A set $S$ is \emph{$\eps$-light}
if $L_S\preceq\eps L$. Question~6 of First Proof~\cite{fp} asks whether
$|S|\ge c\eps n$ is always possible for some universal $c>0$.
Wolz and Alth\"ofer~\cite{wa,report} proved $c\le1/2$ using a matching.
Their experiments suggested equality. For the unit-weight $K_n$,
Dillerop~\cite[\S4.3]{dillerop} computes the least $q$ with $L_S\preceq qL$
as $|S|/n$ for $|S|\ge2$. Thus $m=\lceil\eps n/2\rceil$ vertices suffice,
since $m\le\eps n$ whenever $m\ge2$.

\begin{theorem}
Let $G=(V,E)$ be a finite undirected weighted graph on $n$ vertices
with edge weights $w_e\ge0$. For every $0<\eps<1$ there is a set $S\subseteq V$
such that $|S|\ge\eps n/2$ and $L_S\preceq\eps L$.
The factor $1/2$ is sharp even for unweighted simple graphs.
\end{theorem}

\begin{proof}
Set $p=\eps/2$. We place the vertices on the circle $\T$ of circumference one
so that the Laplacian of \emph{all} edges of circular length less than $p$
is bounded by $\eps L$. To count just those edges in a second variation,
we want a periodic function with second derivative
$\eps-\mathbf1_{\{s<p\}}$, where $s=\dist(t,\Z)$. This has mean zero
since $2p=\eps$. Take
\[
 W(t)=\tfrac12\big((\eps-1)s^2+(s-p)_+^2\big),
 \qquad a_+=\max\{a,0\}.
\]
The slopes agree at $s=p$ and vanish at $s=0$ and $s=1/2$.
Thus $W$ is $C^1$ and has the desired second derivative away from the
junctions. In particular $W(t)-\eps t^2/2$ is concave on $\R$, so
\[
 W(t+h)+W(t-h)-2W(t)\le\eps h^2 \qquad (t,h\in\R).
\]
If $s+|h|<p$, the left side equals $(\eps-1)h^2$ by the inner quadratic.

Orient each edge $e=ij$ arbitrarily and write $d_e x=x_i-x_j$.
By compactness, choose $\theta\in(\T)^V$ minimizing
$F(\theta)=\sum_{e\in E}w_e W(d_e\theta)$.
Let $A=\{e\in E:\dist(d_e\theta,\Z)<p\}$, using any real lifts.
Given $x\in\R^V$, choose $a>0$ small enough that
$\dist(d_e\theta,\Z)+a|d_e x|<p$ on every edge of $A$. Hence
\[
\begin{aligned}
 0&\le F(\theta+ax)+F(\theta-ax)-2F(\theta)\\
 &\le a^2\Big(\eps\sum_{e\in E}w_e(d_e x)^2-
                   \sum_{e\in A}w_e(d_e x)^2\Big).
\end{aligned}
\]
Since $x$ was arbitrary, the Laplacian of $(V,A)$ is bounded by $\eps L$. Every half-open arc of length $p$ induces
only edges in $A$, so its vertices form an $\eps$-light set. A uniformly
translated arc contains $pn$ vertices on average, hence some arc contains
at least $pn$.

In the unit-weight $K_2$, the full set has $L_S=L\ne0$, so a light set
has at most one vertex for $\eps<1$. Thus $2c\eps\le1$.
Letting $\eps\uparrow1$ gives $c\le1/2$.
\end{proof}

\newpage
\para{A joint partition bound}
For every integer $k\ge1$, we can color $V$ with $k$ colors so that
\[
                         \sum_{j=1}^{k} L_{S_j} \preceq \frac{2}{k}\,L .
\]
Here $S_j$ is the possibly empty class of color $j$. For $k=1,2$ any coloring works,
since the sum is at most $L$. For $k\ge3$, take $\eps=2/k$ and divide the circle
into $k$ equal half-open arcs. All monochromatic edges belong to $A$.
The leading constant $2$ is asymptotically sharp. In the
unit-weight $K_{k+1}$ two vertices $u,v$ share a class. On $x=e_u-e_v$ their
edge alone contributes $4$, whereas $x^\top Lx=2(k+1)$. The factor for
$k$ classes must therefore be at least $2/(k+1)$.

\para{An integer refinement}
For $1\le r\le n$, some $r$-set satisfies $L_S\preceq qL$ with $q=2(r-1)/n$.
This is immediate for $q\ge1$. Otherwise apply the theorem with
$\eta\downarrow q$, $q<\eta<1$. Since $\eta n/2>r-1$, we can keep just $r$
vertices, which only decreases $L_S$. By finiteness one $r$-set works along a
subsequence, and the positive semidefinite cone is closed.

\para{Related work}
Spielman~\cite{spielman} proves $c=1/42$ in the official solution and
OpenAI~\cite{openai} proves $c=1/256$. Alth\"ofer and Wolz~\cite{report}
report refinements including $3/40$, formalized for simple graphs by
\mbox{FrenzyMath}~\cite{archon}. Shengtong Zhang and Wilson Lin at Cursor~\cite{cursor}
use mixed characteristic polynomials to obtain a joint partition factor
$(1+\sqrt2)^2/k$ and $c=(2-\sqrt2)/4$. Alth\"ofer and Wolz~\cite{report}
also report $c=(18-12\sqrt2)/7$.

Wenlin Zhang and Haobo Ma~\cite[\S7]{zm} study a cyclic discrepancy approach
to $c=1/2$, leaving open whether a feasible bin exists at every step.

Related circle energies occur in synchronization~\cite{ss} and
Max-Cut~\cite{st,sem}. At $\eps=1/2$, the kernel in~\cite[Eq.~(13)]{sem}
satisfies $\Phi(4t)=1+64W(t)$. Here the curvature for general $\eps$
gives one matrix inequality for all short edges together.

\para{Formal verification}
The theorem, the joint partition bound, both sharpness arguments
and the integer refinement have been formally verified in Lean~4.28.0
with Mathlib.

\para{Acknowledgment}
I have worked on Question~6 with several large language models since it
was posted in February 2026. ChatGPT (GPT-6.3 Astra, persistent mode)
ultimately solved the sharp-constant problem by finding the periodic
proof of $c=1/2$ presented here. It also produced the Lean formalization and
helped prepare this note.

\end{document}